\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype,fancyhdr,xcolor}
\usepackage[letterpaper,textwidth=6.42in,textheight=9.09in,headheight=14pt,headsep=15pt,footskip=24pt]{geometry}
\definecolor{ink}{HTML}{153F56}
\definecolor{note}{HTML}{374D59}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The Hadamard maximal determinant problem at orders 27 and 29},
pdfauthor={Haozun Huang},
pdfsubject={Computer-assisted proof by enumeration of positive definite Gram matrices},
pdfkeywords={Hadamard maximal determinant problem, D-optimal designs, sign matrices, Gram matrices, principal minors, orders 27 and 29}}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\subjclass}[2][2020]{\noindent\textit{#1 Mathematics Subject Classification.} #2.\par}
\newcommand{\keywords}[1]{\noindent\textit{Keywords.} #1.\par}
\newcommand{\blackcell}{\vrule width 3.85pt height 3.85pt depth 0pt}
\newcommand{\whitecell}{\kern3.85pt}
\begin{document}
\setlength{\abovedisplayskip}{7.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7.5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The Hadamard maximal determinant problem\\[3pt] at orders 27 and 29\par}
\vspace{9pt}
{\large\href{https://orcid.org/0009-0001-3656-0400}{Haozun Huang}}\par
\vspace{4pt}
{\small\color{note}22 December 2026 \quad $\cdot$ \quad \doi{10.5281/zenodo.25535709}}
\end{center}
\begin{abstract}
For the Hadamard maximal determinant problem, let $g(n)$ denote the largest
absolute determinant of an order-$n$ sign matrix divided by $2^{n-1}$.
We give a computer-assisted proof that $g(27)=546\cdot6^{11}$ and
$g(29)=320\cdot7^{12}$, establishing optimality of the constructions of
Tamura and Solomon. At order 29 this closes the gap below the upper bound
$329\cdot7^{12}$ of Brent, Orrick, Osborn and Zimmermann and disproves
the divisibility pattern they discussed. At order 27 a quantitative
Schur complement estimate permits at most two exceptional inner products,
and both normalized Gram matrices of every maximizer have block sizes
$6,7,7,7$. At order 29 we retain all fourteen possible inner products
and test the row and column Grams jointly. Two separately implemented
enumerations agree up to simultaneous row and column permutation in both
directions at each order.
\end{abstract}
{\small
\subjclass[2020]{Primary 05B20, 15A15. Secondary 62K05}
\keywords{Maximal determinants, D-optimal designs, sign matrices, Gram matrices}
}
\section{Extremal determinants and equality}
A \emph{sign matrix} has entries in $\{-1,1\}$. Write
\[
 k(X)=2^{1-n}|\det X|,\qquad
 g(n)=\max_{X\in\{-1,1\}^{n\times n}} k(X).
\]
Subtracting the first row from each other row proves integrality.
Making the first row and column positive shows that $g(n)$ is also
the largest absolute determinant of an order-$(n-1)$ zero-one matrix.
For odd $n$, normalize signs so that every row and column has an
even number of negative entries. Let $J_s$ be the $s$ by $s$ matrix
of ones.

\begin{thm}\label{A}
The maximum at order $27$ is $g(27)=546\cdot6^{11}=198\,087\,192\,576$.
For every sign-normalized maximizer $X$, each of $XX\T$ and $X\T X$
is, up to simultaneous permutation of its rows and columns,
\[
 24I+4\operatorname{diag}(J_6,J_7,J_7,J_7)-J_{27}.
\]
\end{thm}
\begin{thm}\label{B}
The maximum at order $29$ is $g(29)=320\cdot7^{12}=4\,429\,211\,904\,320$.
\end{thm}
\begin{cor}\label{div}
The proposed pattern $m^{2m-1}\mid g(4m+1)$
\cite[\S7.1]{booz} fails for $m=7$, since $v_7(g(29))=12$.
\end{cor}

\paragraph{Relation to earlier work.}
Tamura's construction \cite{brent27,tam} gives the first lower bound,
and Solomon's, reported by Orrick, Solomon, Dowdeswell and Smith
\cite{osds}, gives the second. Denote their values by $R_{27},R_{29}$.
Ehlich's bound \cite{eh} gives $g(27)\le204\,790\,288\,427$.
For order 29, Barba's bound \cite{barba} is $\sqrt{57}\,7^{14}$.
Brent et al.\ \cite[\S7]{booz} excluded $9\,587$ candidate Gram matrices
to obtain $g(29)<329\cdot7^{12}$. We use their idea of comparing the
two Grams. Theorem~\ref{A} classifies Gram matrices up to permutation,
allowing inequivalent sign matrices with the same Gram. Theorem~\ref{B}
concerns the value alone.

\paragraph{Proof architecture.}
The central difficulty is to retain every possible maximizer while
testing only a small fraction of the sign matrices. At order 27 we
compare the gain from correcting three exceptional pairs
with the full gap to Ehlich's bound (Proposition~\ref{exc}).
A largest principal block of codimension two then permits a common
search at both orders. The two missing profiles need different thresholds,
and their relative placements matter even after both have been sorted
(Lemma~\ref{loss}). Finally a single candidate for the opposite Gram
must supply \emph{all} the required diagonal moments
(Proposition~\ref{dual}). Section~\ref{sec:run} gives the counts that
finish the proofs.

\paragraph{External inputs and conventions.}
We adapt the principal-minor search, local square classes and compressed
columns of Uyar's order-23 preprint \cite{uyar}. We derive the search
inequalities here and use the Hilbert-symbol formulas of Serre
\cite{serre}. The finite calculation uses integer programs. The archive
\cite{archive} supplies witnesses, candidate lists, two generators and
permutation certificates. The two extremal statements are unchanged
from \href{https://doi.org/10.5281/zenodo.25514679}{the original deposit}.
The present edition adds the second enumeration, its comparison in both
directions, and a precise account of the formal results.

\paragraph{Witnesses and normalization.}
The left panel of Figure~\ref{fig:signs} uses generator 1 of Brent's
collection \cite{brent27}, with row signs and order adjusted.
The right panel uses the order-29 array in \cite{cat}.
Fraction-free elimination \cite{bareiss} gives the absolute determinants
\[
 13\,293\,406\,466\,724\,593\,664,\qquad
 1\,188\,957\,517\,256\,767\,569\,920.
\]
We also check the two Gram determinants separately.

\begin{figure}[ht]
\centering
\begin{tabular}{@{}c@{\hspace{4em}}c@{}}
\vbox{\offinterlineskip\color{ink}
\hbox{\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell}
\hbox{\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell}
\hbox{\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell}
\hbox{\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell}
\hbox{\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell}
\hbox{\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell}
\kern2.55pt
\hbox{\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell}
\hbox{\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell}
\hbox{\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell}
\hbox{\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell}
\hbox{\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell}
\hbox{\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell}
\hbox{\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell}
\kern2.55pt
\hbox{\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell}
\hbox{\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell}
\hbox{\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell}
\hbox{\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell}
\hbox{\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell}
\hbox{\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell}
\hbox{\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell}
\kern2.55pt
\hbox{\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell}
\hbox{\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell}
\hbox{\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell}
\hbox{\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell}
\hbox{\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell}
\hbox{\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell}
\hbox{\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell}
} &
\vbox{\offinterlineskip\color{ink}
\hbox{\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell}
\hbox{\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell}
\hbox{\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell}
\hbox{\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell}
\hbox{\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell}
\hbox{\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell}
\hbox{\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell}
\hbox{\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell}
\hbox{\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell}
\hbox{\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell}
\hbox{\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell}
\hbox{\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell}
\hbox{\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell}
\hbox{\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell}
\hbox{\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell}
\hbox{\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell}
\hbox{\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\blackcell\blackcell}
\hbox{\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell}
\hbox{\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell}
\hbox{\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell}
\hbox{\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell}
\hbox{\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell}
\hbox{\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell}
\hbox{\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell}
\hbox{\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell}
\hbox{\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell}
\hbox{\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell}
\hbox{\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\whitecell\whitecell\blackcell\blackcell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell}
\hbox{\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\whitecell\whitecell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\whitecell\blackcell\blackcell\whitecell\whitecell\blackcell\whitecell\whitecell\whitecell\blackcell\blackcell}
}\\[3pt]
\small Order 27 & \small Order 29
\end{tabular}
\caption{Sign witnesses. A filled square means $-1$. The gaps on the left separate the four row classes.}\label{fig:signs}
\end{figure}

For odd $n$, first change row signs until every row has an even number of
negative entries. The number of columns with odd negative count is
then even. Changing the signs of these columns preserves the row
condition and gives the same condition on the columns. Hence every
entry of either
\[
 G=XX\T,\qquad H=X\T X
\]
is congruent to $n$ modulo 4. This follows by counting the coordinates
at which two sign vectors disagree. We may assume $X$ invertible, so
the Gram matrices are positive definite and off-diagonal entries have
absolute value less than $n$.

For any principal block $A$ of size $j>0$ write
\begin{equation}\label{norm}
 d(A)=4^{1-j}\det A,\qquad K_A=4d(A)A^{-1},\qquad d(\varnothing)=4.
\end{equation}
Subtracting one row from the other rows of any square submatrix shows
that its determinant has the required power of 4. In particular $d$
and the entries of $K_A$ are integers. The diagonal entries of $K_A$
are the $d$-values after deleting the corresponding point. For the
full matrix $d(G)=k^2$, where $k=k(X)$. The cut on $k$ is thus a square cut on $d(G)$.

\section{A quantitative reduction at order 27}\label{sec:red}
We first recall the block extremum and give a proof for the exact
normalization used here. Fix $n\equiv3\pmod4$, $n\ge7$, and $0\le j\le n$.
Let $U_j$ be the largest $d$ among positive definite integral symmetric
matrices of order $j$ with diagonal $n$ and all other entries $-1$ modulo
4. There are finitely many, by the two-point principal minors.

\begin{lemma}[Block extremum]\label{blocks}
Put $a=n-3$ and $h=a/4$. Then $U_0=4$ and for $j>0$,
\begin{equation}\label{part}
 U_j=\max_{r_1+\cdots+r_s=j}
 h^{j-s}\prod_{\nu=1}^s(h+r_\nu)
 \left(4-\sum_{\nu=1}^s\frac{r_\nu}{h+r_\nu}\right),
\end{equation}
where the maximum ranges over all partitions into positive parts.
\end{lemma}
\begin{proof}
Set $Q_j=4U_j/U_{j-1}$, so $Q_1=n>a$. In a maximizer of order $j-1$,
the one-point Schur complement of any point has value
$s\ge Q_{j-1}$. Copy that point, using 3 between it and its copy.
After eliminating all other points, the new two-point block has
diagonal $s$ and off-diagonal $s-a$. Inductively $s>a$, so it is
positive definite and $Q_j\ge 2a-a^2/s>a$. Thus every one-point
complement of a maximizer exceeds $a$.

Delete two points of a maximizer. Write $B$ for the remaining matrix,
$x,y$ for the two profiles into $B$, and $z$ for their mutual entry. Put
\[
 A=x\T B^{-1}x,\quad C=y\T B^{-1}y,\quad b=x\T B^{-1}y,\quad m=(A+C)/2 .
\]
At order two these four quantities are zero. Deleting a coordinate
does not increase the inverse quadratic form on the restricted vector,
as is seen by maximizing $2v\T u-u\T B u$ over $u$.
The one-point bounds therefore give $A,C<3$ and $|b|<3$.
The determinant of the two-point complement is
\begin{equation}\label{F}
 F=(n-A)(n-C)-(z-b)^2=\frac{16d(G)}{d(B)},
\end{equation}
where $G$ here denotes the matrix before deletion.
For $z\le-5$ or $z\ge7$, moving $z$ towards zero by 4 increases $F$
and preserves positive definiteness. For $z=3$ and $x\ne y$, copy $x$
onto $y$ or vice versa. The average of the two new determinants of the
complement exceeds $F$ by
\[
 3(A+C-2b)-(AC-b^2)>0
\]
since $AC-b^2\le A(A+C-2b)$ and $A<3$. Both copies have positive
complements. This contradicts maximality. Thus edges of value 3
join identical profiles and partition the points into cliques.
The resulting form $aI+4\bigoplus_\nu J_{r_\nu}-J$ is positive definite
since $\sum r_\nu/(a+4r_\nu)\le j/(n+1)<1$. The rank-one determinant
formula gives \eqref{part}.
\end{proof}

For $n=27$, complete enumeration of the partitions in \eqref{part} gives
\[
 V=U_{25}=1\,036\,520\,917\,757\,853\,696\,000,\qquad
 U=U_{27}=41\,939\,062\,234\,274\,385\,100\,800 .
\]
The latter maximum occurs at $(5,5,5,4,4,4)$. To reproduce both
comparisons, start with $(p,w)=(1,0)$. For each successive part $r$,
put $c=6^{r-1}(6+r)$ and replace $(p,w)$ by
$(pc,wc+pr6^{r-1})$. The terminal value is $4p-w$. Enumerating
positive parts in nonincreasing order includes each partition once.
For $(7,7,7,6)$ the value is
\[
 6^{23}(4\cdot12\cdot13^3-6\cdot13^3-3\cdot7\cdot12\cdot13^2)=R_{27}^2.
\]
We next pass from the relaxed maximizer in Lemma~\ref{blocks} to a
bound on \emph{every} matrix at least this good.

\begin{prop}\label{exc}
Let $G$ belong to the order-27 relaxation with $P=d(G)\ge R_{27}^2$.
Every off-diagonal entry lies in $\{-5,-1,3,7\}$. At most two unordered
pairs have values in $\{-5,7\}$.
\end{prop}
\begin{proof}
For any pair use \eqref{F}. Cauchy--Schwarz gives $m\ge |b|$, so
\begin{equation}\label{lowerF}
 \frac{75712}{125}=\frac{16R_{27}^2}{V}\le\frac{16P}{V}\le F
 \le(27-m)^2-(z-b)^2\le(27-|b|)^2-(z-b)^2 .
\end{equation}
The determinant is increased by any change that increases $F$. The
positive diagonal of the complement is unchanged, so positive
definiteness is preserved as well.

Suppose $|z|\ge9$. The bound $F\le(27-|b|)^2$ and $|b|<27$ give
$|b|<9$, hence $F\le648-36|b|$. Move $z$ by 8 towards zero.
The increase is
\[
 \Delta F=16(|z-b|-4)\ge16(5-|b|)\ge\tfrac49(F-468).
\]
Writing $P'$ for the resulting value of $d$, multiplication by
$d(B)/V$ gives
\[
 \frac{16P'}{V}\ \ge\ \frac{16P}{V}
       +\frac49\left(\frac{16P}{V}-468\right)
   >\frac{611776}{945}=\frac{16U}{V}.
\]
This contradicts the definition of $U$. The congruence leaves the four
values asserted.

Now fix an exceptional pair, so $z=-5$ or $7$. First $|b|<5$ by
\eqref{lowerF}, and then $F\le(27-|b|)^2-(5-|b|)^2$ gives $|b|<3$.
Put $u=|z-b|-5$. Moving $z$ inwards by 4 gives
$\Delta F=8(3+u)>0$. We need a lower bound on this gain relative to $F$.

A lower bound for $m+b$ will control this gain even when the mixed
term nearly cancels it. Since $\|x+y\|^2\ge100$, the target
$m+b>3/5$ asks for $\lambda_{\max}(B)<250/3$. To prove it, use
$\tr B=25\cdot27$. Given the largest eigenvalue $\lambda$, the
arithmetic-geometric mean bound on $\det B$ is
$\lambda((25\cdot27-\lambda)/24)^{24}$, decreasing for $\lambda\ge27$.
Fischer's inequality gives $\det G\le27^2\det B$, whereas
\[
 250(3\cdot25\cdot27-250)^{24}27^2
    <4^{26}R_{27}^2\,3^{25}24^{24}.
\]
Every coordinate of $x+y$ is 2 modulo 4. Consequently
\[
 2m+2b=(x+y)\T B^{-1}(x+y)\ge 100/\lambda_{\max}(B)>6/5 .
\]
For $z=-5$ we have $u=b$. For $z=7$ we have $u=2-b$ and $m\ge b$.
In both cases $m\ge3/5-u$, so
\[
 F\le(27-3/5+u)^2-(5+u)^2
     =\frac{13589}{25}+\frac{214}{5}(3+u).
\]
Thus $\Delta F\ge(20/107)(F-13589/25)$. With $L=16P/V$ we get
\begin{equation}\label{iter}
 L'\ge L+\frac{20}{107}\left(L-\frac{13589}{25}\right).
\end{equation}
Each correction removes exactly one exceptional pair, even if two
pairs share a point. Every corrected matrix remains in the relaxation
and above the original threshold. Iterating \eqref{iter} three times
from $75712/125$ gives $99145337396/153130375>611776/945$, again
impossible.
\end{proof}

\section{A covering search by principal minors}\label{sec:tree}
We search for $k>c$, writing $T=c^2$. The two cuts are
\[
 c_{27}=R_{27}-1,\qquad c_{29}=R_{29}.
\]
Thus order 27 includes the record. Proposition~\ref{exc} applies to
every required integral square at that cut. At order 29 we make no
exception count restriction and use every digit
\begin{equation}\label{alph}
 1+4t,\qquad -7\le t\le6 .
\end{equation}
The search keeps positive definite principal blocks that satisfy
necessary inequalities. We describe these inequalities first, since
they also explain which symmetries may be used safely.

\subsection{Choosing a core}
For a possible full matrix choose a principal block of order $n-2$
with maximum determinant among all such blocks. From this core delete
one point at a time, always maximizing the determinant of the
remaining block within the current one. Reverse this chain to obtain
a construction starting from one point. Ties are allowed at every
step. We never assume that the intermediate blocks are globally
maximal among all blocks of their size.

Write $A$ for the current block, $j$ for its order, $d=d(A)$,
$K=K_A$, and $b=\max_i K_{ii}$. For a new column $v$ put
\[
  u=Kv/4,\qquad e=(nd-u\T v)/4 .
\]
By the Schur complement formula $e$ is the new $d$-value.
The bordered inverse, with the normalization \eqref{norm}, is
\begin{equation}\label{border}
 K_{\rm new}=
 \begin{pmatrix}
 (eK+uu\T)/d & -u\\
 -u\T & d
 \end{pmatrix}.
\end{equation}
The deletion of any old index must give a value no larger than $d$.
Consequently
\begin{equation}\label{test}
 eK_{ii}+u_i^2\le d^2\quad\text{for every }i,\qquad eb\le d^2.
\end{equation}
For the last two points this holds for \emph{both} single extensions,
since replacing one point of the core by either outside point cannot
increase its determinant.

If the second profile is $w$, its single extension has value $f$ and
the mutual inner product is $y$, put
\begin{equation}\label{two}
 z=(dy-u\T w)/4,\qquad D=d(G),\qquad dD=ef-z^2 .
\end{equation}
The mixed minor $z$ is integral by the same
subtraction argument as in \eqref{norm}.

\begin{lemma}\label{powers}
Every chosen block of size $j\le n-2$ satisfies
$d^{r+1}>Tb^r$, where $r=n-j$. For $j<n-2$ the next extension satisfies
\[
 e>\left\lfloor (Td^{r-1})^{1/r}\right\rfloor .
\]
\end{lemma}
\begin{proof}
At the core, $Td<ef\le d^4/b^2$, which proves the first assertion
for $r=2$. Going back one step, the maximal deletion of the extended
block has value $d$. By induction $e^r>Td^{r-1}$, giving the second
assertion. Multiplication by $b^r$ and \eqref{test} give the first.
\end{proof}

\subsection{Enumerating one profile}
For the first $i$ coordinates of the profile let $e_i$ be the bordered
value and $d_i$ the value before bordering. Initially $e_0=n,d_0=4$.
Let $u_i^*$ be the last coordinate of $K_{A_i}v_{1:i}/4$ for this
prefix $A_i$. Applying \eqref{two} to its last old point and the new
point gives
\[
 e_i=(d_i e_{i-1}-(u_i^*)^2)/d_{i-1}.
\]
Compute this once with the current entry set to $-1$ or $1$ according
to the order. A change by $4t$ increases $u_i^*$ by $td_{i-1}$, hence
subtracts $2tu_i^*+t^2d_{i-1}$ from the initial $e_i$.

The ratio $4e_i/d_i$ is the Schur complement of the new point over the
first $i$ old points. It cannot increase as more old points are used.
If the final requirement is $e>L$, an intermediate value must exceed
$\lfloor d_iL/d\rfloor$. We use the possibly weaker integer test
\[
 e_i>\left\lfloor
 \frac{d_i\lfloor 2^{38}L/d\rfloor}{2^{38}}\right\rfloor
\]
and the exact test at the end. Positivity of the last complement
guarantees positivity of the extended block. Test \eqref{test} is
applied to the entire profile. All reorderings of a stored block are
simultaneous row and column permutations. The prefix test is valid in
any such order.

\subsection{Pairing the outside points}
At a core a solution must have $ef>Td$. First collect all eligible
single extensions with $e>\lfloor\sqrt{Td}\rfloor$. This set must be
nonempty. Let $E$ be its largest value. Complete the list with all
eligible extensions satisfying
\[
 \lfloor Td/E\rfloor < f\le\lfloor\sqrt{Td}\rfloor.
\]
Indeed $\max(e,f)^2\ge ef>Td$, but the smaller value need only
exceed $Td/E$. Requiring both profiles to pass the first cut could
lose a solution.
Sort by decreasing value and examine unordered pairs, allowing a
profile to occur twice. It is enough to have the first member in the
first list and $f>\lfloor Td/e\rfloor$. Test \eqref{two} for each
permitted relative placement and mutual entry. We require $D>T$ and
$D$ a perfect square. At order 27 count the exceptional entries of
the core, both profiles and the mutual entry together.

For profile enumeration use equal rows of $A-24I$ at order 27 or of
$A-28I$ at order 29. Each class admits every permutation while fixing
$A$. A single profile can therefore be sorted within classes. For a
pair, fix the first in sorted order. At order 27, whenever both
profiles vary in a class, enumerate all multiset permutations of the
second there. At order 29, arrange the second profile freely subject
to its multiplicities, retaining descending order only where the first
profile is constant within the class. If either profile is constant,
one relative order suffices. These rules exhaust all placements modulo
the stabilizer used. In particular, they do not require a nonidentity
automorphism of the final Gram matrix.

Both searches use color refinement to reorder stored
triangles. They compare the \emph{entire} resulting arrays when
removing duplicates. A color collision can change the order and leave
extra representatives. It cannot identify distinct arrays. A block
that reappears in two batches may be extended twice. None of these
choices removes a necessary branch.

\subsection{An integer pretest for relative placements at order 29}
Within each class only the scalar product of the two digit vectors
affects the determinant. Its loss under permutation gives a short
integer interval on which we can discard a pair before enumerating
any placements.
Let $\alpha,\beta$ be the digit vectors of two sorted profiles, so
$v=\mathbf1+4\alpha$ and $w=\mathbf1+4\beta$. Write $\beta'$ for a
placement obtained by permuting within the classes, and define
\[
 h=\alpha\T\beta-\alpha\T\beta'.
\]
By the rearrangement inequality, $0\le h\le h_{\max}$, where the
maximum is obtained by reversing the second vector within each class.
This loss is measured in the \emph{digits}, not in the inner products.

\begin{lemma}\label{loss}
Let $z_0,D_0$ be computed by \eqref{two} for the sorted pair and mutual
entry 1. For the new placement and mutual entry $1+4t$,
\begin{align}
 z&=z_0+d(t+h/7),\label{shift}\\
 49D&=49D_0-(14z_0+dh)h-(98z_0+14dh)t-49dt^2 .\label{lossformula}
\end{align}
\end{lemma}
\begin{proof}
The vector $\delta=\beta'-\beta$ has sum zero within each class.
Thus $(A-28I)\delta=0$, because the corresponding columns are equal.
It follows that $K\delta=(d/7)\delta$. The change in the mixed minor
is $dt-u\T\delta$, and
$u\T\delta=v\T K\delta/4=-(d/7)h$. This proves \eqref{shift}.
Subtract the two identities $dD=ef-z^2$ to obtain \eqref{lossformula}.
\end{proof}

For each integer from 0 through $h_{\max}$, even those that no
permutation realizes, test whether the right side $s$ of \eqref{lossformula} is 49
times a square bigger than $T$. The exact test is $s>49T$, $s=r^2$ and $7\mid r$.
Scan $t$ from zero in either direction within \eqref{alph}. Consecutive
differences decrease by $98d$ along each scan, so one may stop when
the value is at most $49T$ and the last change was nonpositive.
Discard the pair only when all such tests fail. On success, enumerate
the actual placements and evaluate \eqref{two} again. This pretest
cannot exclude a successful placement.

\section{Local tests and sign columns}\label{sec:cols}
The local test is a necessary condition on a single Gram. The column
test compares two Grams at fixed $k$. For that comparison we must
first unite the outputs of all batches.
\subsection{A rational obstruction before pairing}
Since $G=XX\T$ with $X$ invertible, $G$ is rationally congruent to the
identity. For each prime $p$ its Hasse invariant must therefore be 1
\cite[Chs.~III--IV]{serre}. If $d_i$ are the normalized leading minors
and $d_0=4$, the diagonal pivots $4d_i/d_{i-1}$ have square classes
$d_{i-1}d_i$. The product of the preceding pivots has square class $d_{i-1}$.
Bimultiplicativity therefore gives the invariant
\begin{equation}\label{hasse}
 \prod_i (d_{i-1},d_{i-1}d_i)_p .
\end{equation}
In particular when the full value is a square the last two factors
are $(d,de)_p(e,e)_p$. Thus a profile that cannot yield invariant 1
can be rejected before the second profile is known. Reversing the last
two points shows that both profiles must pass.

For clarity, write $x=p^a u$, $y=p^b v$ with $p$-adic units $u,v$.
For odd $p$ the exponent of $-1$ in $(x,y)_p$ is
\[
 ab(p-1)/2+b\,\epsilon_p(u)+a\,\epsilon_p(v)\pmod2 ,
\]
where $\epsilon_p$ is 0 on squares and 1 on nonsquares of the residue
field. For $p=2$ use
\[
 \frac{u-1}2\frac{v-1}2+a\frac{v^2-1}8+b\frac{u^2-1}8\pmod2 .
\]
The generators test all 15 primes through 47. A separate check
recomputes \eqref{hasse} using unscaled leading minors at 2 and every
odd prime dividing $k$. For any other odd prime the matrix is
unimodular there and diagonalizes over $\Z_p$ with unit pivots.
Indeed, if no diagonal is a unit, an off-diagonal unit yields a unit
norm on a sum of two basis vectors. Split off a unit vector and
continue. The remaining places thus give 1 automatically, including
the real place by positive definiteness.

\subsection{The column set}
From now on put $K=4k^2G^{-1}$ at full order. If $x=Xe_j$ is a column,
then $G^{-1}x=X^{-\mathsf T}e_j$. Hence
\begin{equation}\label{normcol}
 x\T Kx=4k^2,\qquad Kx\equiv0\pmod{2k}.
\end{equation}
The congruence follows because each cofactor of $X$ is divisible by
$2^{n-2}$. Two distinct columns have $x\T Ky=0$.
These are necessary conditions on sign vectors.

Here is a useful integer version of the norm argument. Let $X$ be any
square integer matrix, $G=XX\T$ and $K$ symmetric with $KG=qI$.
For $L=X\T KX$ we have $L^2=qL$ and $\tr L=nq$. Each diagonal entry
satisfies
\[
 L_{ii}^2\le\sum_j L_{ij}^2=qL_{ii},\qquad
 (L_{ii}-q)^2\le q^2-qL_{ii}.
\]
The right sides of the second inequalities sum to zero, so $L_{ii}=q$ for all $i$.
This argument requires no inversion or hypothesis on the sign of $q$
and is used in the Lean proof.

For column generation, partition the points into classes whose
internal permutations preserve $G$. At order 27 use equal rows of
$G-24I$. At order 29 put two points in the same class if their
transposition preserves $G$, testing equality outside the two positions.
This is an equivalence relation by conjugation of transpositions.
In each case the permutations also preserve $K$. Use $l_i$ for class
sizes and $s_i$ for the sum of the signs of $x$ in class $i$.
For $u$ in class $i$ and $v$ in class $j$, write
\begin{equation}\label{classes}
 K_{uv}=B_{ij}+[u=v]c_i,\qquad
 (Kx)_u=(Bs)_i+c_i x_u,\qquad
 x\T Kx=s\T Bs+\sum_i c_i l_i .
\end{equation}
Take $c_i=0$ on singletons. Otherwise $c_i>0$ by evaluating on a
difference of two coordinate vectors. The program verifies the
decomposition entry by entry, as well as $GK=4k^2I$.

The sums $s_i$ range independently from $-l_i$ through $l_i$ in
steps of two. Choose a class $a$. An overall change of sign ensures
that some sign in it is positive. Hence $s_a>-l_a$ and
\[
 \sum_i B_{ai}s_i\equiv-c_a\pmod{2k}.
\]
Split the classes into two parts. Store the partial sums of the
first part by residue, then enumerate the second part and retrieve
\emph{all} complementary residues. Full residues are compared within
each bucket. For every match, check the congruence in \eqref{normcol}
for each sign present in each class and check the exact norm.
The remaining types are identified under a global sign change.
A type determines the vector up to this change and within-class
permutations. Call the resulting set $\mathcal C(G)$.

\subsection{Comparing the two sides}
\begin{prop}[Two-sided moment test]\label{dual}
Let a list of candidate Grams contain representatives, up to simultaneous
permutation, of both sides of every proposed factorization at the cut.
For a realizable $G$ in the list there must be an $H$ in the list having
the same $k$ and the same traces of powers 2, 3 and 4. For this
\emph{one} $H$, every diagonal triple
\[
 \big((H^2)_{jj},(H^3)_{jj},(H^4)_{jj}\big)
\]
must belong to the set
\[
 \left\{\left(x\T Gx,x\T G^2x,x\T G^3x\right)
                : x\ \text{represents a type in }\mathcal C(G)\right\}.
\]
\end{prop}
\begin{proof}
If $G=XX\T$ then choose $H=X\T X$. The permitted row and column
permutations are independent. For every $r\ge1$,
\[
 H^{r+1}=X\T G^r X,\qquad
 \tr(H^{r+1})=\tr(G^{r+1}).
\]
On the diagonal, the same column $x=Xe_j$ works for all $r$.
Its values are invariant under the operations used to form column
types. The column belongs to $\mathcal C(G)$ by \eqref{normcol}.
\end{proof}

The test ignores multiplicities, which can only weaken it. It includes
$H=G$ as a possibility. The opposite Gram is sought in the
\emph{whole} final list, across all generation batches. Coverage on the
opposite side follows by applying the same search to $X\T$. For our
order-29 cut this test and the empty-column test alone suffice.

\subsection{A one-sided test for the equality calculation}
To avoid relying on a list of opposite Grams at order 27, we also use
projected second moments and orthogonality, following \cite{uyar}.
Let $T_{ij}^*$ be the sum of $G_{uv}$ over the class rectangle
$i\times j$. Summing the outer products of the true columns gives
\[
 (n,T^*)=\sum_{\text{columns}}(1,ss\T).
\]
View symmetric matrices as their lower triangles. Over each of
$\mathbb F_{31}$ and $\mathbb F_{101}$ the target must lie in the
linear span of the available type vectors. This condition allows
arbitrary field coefficients and thus includes every choice of
nonnegative multiplicities.

Suppose a type $s$ is used. For any partner $t$, the contribution of
class $i$ to the ordinary inner product lies in
\[
 [\,|s_i+t_i|-l_i,\ l_i-|s_i-t_i|\,]
\]
and differs from the lower endpoint by a multiple of 4. This follows by
varying the intersection of the two sets of positive positions.
For $K$-orthogonality multiply these intervals by $c_i$, sum them and
add $s\T Bt$. The result must contain zero, and the lower endpoint must
be divisible by the gcd of the nonzero $4c_i$. When all $c_i=0$ the
interval is a single point. These are only necessary tests.

Subtract one copy of $(1,ss\T)$ from the target. The remaining
target must lie in the span of the surviving compatible partner
vectors over each field. A sign reversal preserves the projected
outer product and negates the whole orthogonality condition, so
neither test depends on the representative of a type.
Allow the same type as a partner if it passes the test. Delete $s$
on failure and iterate. By induction no type from a realization can
be lost. A guard for more than 2,000 surviving types reports an
live case without further exclusion.

\section{The finite calculation}\label{sec:run}
Table~\ref{tab:main} gives the computation needed to finish the proofs.
Here a representative is an actual stored lower triangle. Two distinct
triangles may still be isomorphic. Conversely, merging equal triangles
never merges distinct labelled matrices. All counts in a row refer to
the same cut and the same representation convention.

\begin{table}[ht]
\centering
\caption{Terminal decisions. In the order-27 column the record is
included. At order 29 it is excluded. A dash denotes an unused test.}
\label{tab:main}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & $n=27$ & $n=29$\\
\midrule
Cut $c$ for $k>c$ & $198\,087\,192\,575$ & $4\,429\,211\,904\,320$\\
Square outputs before duplicate removal & $19\,391$ & $3\,464\,750$\\
Stored representatives & $3\,868$ & $1\,062\,989$\\
Distinct $k$ & $1\,014$ & $26\,281$\\
\midrule
No admissible sign column & $1\,228$ & $529\,553$\\
Outside the projected span & $2\,638$ & ---\\
Eliminated by partner iteration & $1$ & ---\\
No opposite Gram passes the moment test & --- & $533\,436$\\
\midrule
Unexcluded representatives & $1$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Completion of the proof of Theorem~\ref{A}]
Any matrix attaining or exceeding the record has a normalized Gram
satisfying Proposition~\ref{exc}. Choose a descending chain as in
Section~\ref{sec:tree}. Starting from the one-point block, all members
of this chain occur up to permutation. Indeed the threshold and deletion
tests are necessary, each profile can be put into the required order,
and a change of representative carries the next extension along by the
same permutation. At the last two points the larger profile passes the
first cut. The other passes either the first or the second. Their
relative arrangement is among those examined. The local conditions
and the square test hold for any actual realization. Thus a representative
must reach the list in Table~\ref{tab:main}.

The one-sided exclusions of Section~\ref{sec:cols} leave only entry
2761, indexed from zero. Direct comparison of its entries gives
four classes of sizes $6,7,7,7$, with 3 within and $-1$ between classes.
By \eqref{part} its value is $R_{27}^2$. Figure~\ref{fig:signs}
realizes it. Applying the argument to the transpose proves the same
assertion for the other Gram matrix.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{B}]
At this order \eqref{alph} already contains every possible entry.
The same chain argument applies, with Lemma~\ref{loss} justifying the
additional pretest. If a larger value were attained, both normalized
Grams would be present up to permutation. A true column must pass
\eqref{normcol}, and Proposition~\ref{dual} requires a match with at
least one opposite Gram. The last column of Table~\ref{tab:main}
leaves no such case. The second witness attains the asserted value.
\end{proof}

\paragraph{Checks on the cuts.}
The order-27 search has $2\,355\,670$ stored prefixes at size 23.
It proceeds in batches of at most $100\,000$ from that point.
At order 29 there are $26\,230$ prefixes at size 26. Batches of at most
2,000 produce the size-27 cores. The last join there visits
$51\,739\,673\,666$ pairs before the test \eqref{lossformula}.
The final merge is global. The frequencies in Table~\ref{tab:rare}
show why truncating the alphabet early would need additional proof.

\begin{table}[ht]
\centering
\caption{Infrequent entries after the square and local tests. The
third column counts representatives containing at least one such
entry. A representative may contribute to several rows.}
\label{tab:rare}
\small
\begin{tabular}{@{}crrr@{}}
\toprule
Order & Entry & Representatives & Unordered pairs\\
\midrule
27& $-5$ & 10 & 10\\
27& $7$ & 1 & 1\\
\midrule
29& $-11$ & 18 & 18\\
29& $-7$ & $42\,498$ & $43\,264$\\
29& $9$  & $3\,806$ & $3\,820$\\
29& $13$ & 1 & 1\\
\bottomrule
\end{tabular}
\end{table}

For a second check at order 27, restrict the first list to the $3\,479$
entries strictly above the record. The empty-column test eliminates
1,192 and Proposition~\ref{dual} eliminates all other 2,287. A separate
run with the strict cut gives the same counts. There are $389$
stored representations at equality in the inclusive run.

For order 29 we tested the record itself by lowering $c$ to $R_{29}-1$
and following both known Gram matrices. For each we compute a largest
core by examining all pairs of deletions. Its $d$-value on both sides is
$453\,523\,602\,351\,432\,281\,731\,804$. We check each growth step
along a greedy deletion chain and run the actual two-point join at
that core. A concrete permutation recovers each witness Gram and the
two-sided filter accepts the pair. This is a positive control on two
paths only.

We also performed direct joins without \eqref{lossformula} at the
three inclusive thresholds $a\cdot7^{12}$ for $a=329,326,322$.
They gave respectively $7\,713$, $36\,865$ and $340\,148$
representatives, with $1\,173$, $3\,736$ and $14\,087$ distinct roots.
In each case the root set agrees with the corresponding restriction
of the final list. For $a=329$ and $326$ we also compared the fast
and direct outputs byte for byte. The local tests and isomorphism conventions differ from those of \cite{booz}.

\section{Exact arithmetic and independent enumeration}\label{sec:replay}
\subsection{Exactness of the generators}
All arithmetic that decides a pruning inequality is integral. The
programs use GMP for large powers, integer roots and quotients such
as $\lfloor Td/E\rfloor$. We detail the other bounds because the
products of pairs of normalized minors need not fit in a machine word.

For a positive definite block of size $j$,
\[
 0<d\le4(29/4)^j<2^{85},\qquad
 |K_{uv}|\le4(29/4)^{j-1}.
\]
The second bound uses the diagonal deletion formula and positivity of
$K$. A trial extension of an $i$-point block can have a negative
determinant before rejection. With $i\le27$ and profile entries of
absolute value at most 27, the bordered formula gives
\[
 |d_{\rm trial}|\le
 \left(29+\frac{i^2\,27^2}{29}\right)(29/4)^i<2^{92}.
\]
At a final join both single extensions are positive definite. Cauchy--Schwarz
in the inverse form gives $|z|\le14d$, so
$|D|\le(14^2+(29/4)^2)d$ with $d\le4(29/4)^{27}$. This covers even the
unsuccessful trials. In the pretest $h\le27\cdot13\cdot7$, and the
sum of absolute values of the terms in \eqref{lossformula} is below
$2^{110}$. A surviving node has $L/d\le29/4$ by Lemma~\ref{powers}
and $d/b\le29/4$. This bounds the 38-bit shifts and their products
with prefix values within signed 128-bit arithmetic.

The common exact-division routine in \code{minor.hpp} evaluates
$(ab-cd)/q$ for $q>0$ when the quotient is integral. Integrality
follows from the bordered minor identities. Write $q=2^s q_o$ with
$q_o$ odd. Compute $q_o^{-1}$ modulo $2^{128}$ by seven iterations
of $u\mapsto u(2-q_ou)$ starting at 1. For $s\le32$ the unsigned
low 128 bits of the numerator suffice. Shift them right by $s$,
multiply by the inverse, then take the signed representative modulo
$2^{128-s}$. The above bounds put the quotient strictly inside its
unique signed range. For $s>32$ the code forms the upper product halves
from 64-bit limbs, accounting for signs and the subtraction borrow.
It retains the low 128 bits of the shifted numerator before multiplying
by the inverse. Divisibility by $2^s$ and the output bounds are asserted.

Square testing uses the complete table of squares modulo 65,520, then
integer bisection and exact multiplication. The upper endpoints are
$2^{46}$ for $D$ and $2^{49}$ for $49D$. The matrix power sums in
the moment tests are bounded in absolute value by $29^9$ and use
64-bit accumulators. Colors and bucket numbers may wrap in unsigned
arithmetic. Neither is used as an equality certificate.

\subsection{A second enumeration and a check on the last test}
The second generator, \code{census.cpp}, takes the order and cut as its
mathematical inputs. It starts at one point and reads neither the
witnesses nor the first list. It grows each profile outwards from the
maximum of its concave quadratic. At the final join it searches one
integer interval instead of scanning each loss separately. To see the
equivalence, put $a=6$ or $7$ according as $n=27$ or $29$, and use
digits relative to $-1$ or $1$. In either case the rows used for sorting
are equal in $A-4aI$. The proof of Lemma~\ref{loss} thus gives, with
$z_0$ at the base entry,
\[
 q=at+h,\qquad z=z_0+dq/a,\qquad
 a^2D=a^2D_0-q(2az_0+dq).
\]
Here $(t_{\min},t_{\max})=(-1,2)$ at order 27 and $(-7,6)$ at order 29.
The interval from $at_{\min}$ to $at_{\max}+h_{\max}$ contains every
realizable $q$. Scan away from the maximum in both directions and stop
on each side at the cut. If $h_{\max}=0$ one may simply scan $t$.
A square above the cut triggers enumeration of actual placements,
including the exceptional-pair constraint at order 27. Each accepted
mixed minor is recomputed using the placed digits.

The two lists need not have equal lengths. For each stored triangle
in each list, the comparison records a target index in the other
list and a permutation. A separate program checks bijectivity and
every strict lower-triangular entry after permutation. This establishes
equality of the sets of permutation classes without assuming that the
chosen representatives are canonical.
\begin{center}
\small
\begin{tabular}{@{}crrrrr@{}}
\toprule
Order & First list & Second list & Maps checked & Entries checked & Survivors in second list\\
\midrule
27 & $3\,868$ & $3\,887$ & $7\,755$ & $2\,722\,005$ & 1\\
29 & $1\,062\,989$ & $1\,095\,969$ & $2\,158\,958$ & $876\,536\,948$ & 0\\
\bottomrule
\end{tabular}
\end{center}

A second column program solves $GK=4k^2I$ modulo three primes,
reconstructs by the Chinese remainder theorem and verifies the product
over the integers. It groups equal rows after diagonal subtraction.
A fixed linear combination of the congruences in \eqref{normcol},
constant on each class, joins lists of sign counts. It expands each
match into a column before checking the full congruences, norm and
moments. A sorted trace index supplies the opposite Grams.
On the second lists the two-sided test rejects $1\,230+2\,656$ and
$545\,406+550\,563$ entries, respectively, first for lack of a column
and then for lack of a compatible Gram. The survivor at index $3882$
maps to index $2761$ of the first list. The two generators share the
mathematical reductions. Their agreement checks the implementations,
while the coverage argument is in Sections~\ref{sec:red}--\ref{sec:cols}.

\paragraph{Verification and acknowledgments.}
In the \href{https://github.com/u5n/maxdet-27-29/tree/v2.0.0}{repository}
and deposit \cite{archive}, the first generator and its companion
programs are accompanied by a second search and the two permutation
tables. The standard-library Lean project checks the column
identity, propagation, two-profile inequality and loss identity.
The separate Mathlib development verifies attainment, unconditional
bounds $g(27)\le252\,500\,463\,604$ and $g(29)\le5\,046\,634\,155\,845$,
coverage for its own enumerations and selected exclusions. Its final
reductions still require the full pair checks. Theorems~\ref{A}
and~\ref{B} use the finite calculations above.
Haozun Huang chose the research direction and takes responsibility
for the submission. OpenAI Codex generated the manuscript and assisted
with the arguments, programs and formalization. Huang understood part of the work, including the choice of strategy.
Multiple AI agents reviewed the work, and scripts verified the computational
results. Huang did not personally verify the technical mathematical derivations.


\begin{thebibliography}{10}
\small
\setlength{\itemsep}{2pt}
\bibitem{barba}
G. Barba, Intorno al teorema di Hadamard sui determinanti a valore massimo,
\emph{Giorn. Mat. Battaglini} \textbf{71} (1933), 70--86.
\bibitem{bareiss}
E. H. Bareiss, Sylvester's identity and multistep integer-preserving Gaussian
elimination, \emph{Math. Comp.} \textbf{22} (1968), 565--578.
\doi{10.1090/S0025-5718-1968-0226829-0}.
\bibitem{brent27}
R. P. Brent, \emph{Maximal determinant matrices},
\href{https://maths-people.anu.edu.au/~brent/maxdet/order27/}{order 27}
(\href{https://maths-people.anu.edu.au/~brent/maxdet/order27/generators.txt}{generator 1})
and \href{https://maths-people.anu.edu.au/~brent/maxdet/order29/}{order 29}.
Construction dates credited to H. Tamura (26 August 2005) and B. Solomon (6 July 2002).
\bibitem{booz}
R. P. Brent, W. Orrick, J. Osborn and P. Zimmermann,
\emph{Maximal determinants and saturated D-optimal designs of orders 19 and 37}
(2011), \href{https://arxiv.org/abs/1112.4160}{arXiv:1112.4160}.
\bibitem{eh}
H. Ehlich, Determinantenabsch\"atzung f\"ur bin\"are Matrizen mit
$n\equiv3\bmod 4$, \emph{Math. Z.} \textbf{84} (1964), 438--447.
\doi{10.1007/BF01109911}.
\bibitem{archive}
H. Huang, \emph{The Hadamard maximal determinant problem at orders 27 and 29},
paper, computation and certificates, Zenodo, 2026.
\doi{10.5281/zenodo.25535709}.
\bibitem{cat}
mizopl, \emph{Hadamard Maximal Determinant Catalog \& New Constructive Records},
\href{https://github.com/mizopl/hadamard-maxdet/blob/4f1c7b55b558a1091c2480616ab59ceb5ced465c/matrices/literature_witnesses/n029.txt}{order-29 literature witness},
commit \texttt{4f1c7b55b558} (accessed 22 December 2026).
\bibitem{osds}
W. P. Orrick, B. Solomon, R. Dowdeswell and W. D. Smith,
\emph{New lower bounds for the maximal determinant problem} (2003),
\href{https://arxiv.org/abs/math/0304410}{arXiv:math/0304410}.
\bibitem{serre}
J.-P. Serre, \emph{A Course in Arithmetic}, Graduate Texts in Mathematics 7,
Springer, 1973. \doi{10.1007/978-1-4684-9884-4}.
\bibitem{tam}
H. Tamura, D-optimal designs and group divisible designs,
\emph{J. Combin. Des.} \textbf{14} (2006), 451--462.
\doi{10.1002/jcd.20103}.
\bibitem{uyar}
A. Uyar, \emph{Hadamard's Maximal Determinant Problem at Order 23:
Exact Solution and Quantitative Stability for Orders 3 Modulo 4},
preprint and computation, 12 December 2026. \doi{10.5281/zenodo.25122096}.
\end{thebibliography}
\end{document}